\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,margin=1.05in]{geometry}
\usepackage{amsmath,amssymb,booktabs,array}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={An Additive-Square-Free Word on Five Integers of Diameter 124},pdfauthor={Chunqing Liu and Chuyu Liu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\diam}{diam}
\newcommand{\Z}{\mathbb Z}

\title[Five integers of diameter 124]{An Additive-Square-Free Word on Five Integers of Diameter 124}
\author{Chunqing Liu}\author{Chuyu Liu}
\date{}
\begin{document}
\begin{abstract}
We construct an infinite additive-square-free word with alphabet
$\{0,6,101,116,124\}$. The coding uses blocks of equal sum but unequal
length. A congruence for the number of letters excludes the two
nontrivial configurations left by the equal-sum test; a descent in a
uniform substitution handles coincident offsets. For the resulting
sequence of five labels, the diameter $124$ is sharp under every
injective integer relabeling. In fact, its first $8192$ labels already
force this lower bound. This last assertion concerns the given label
sequence, not all words on five integers.
\end{abstract}
\maketitle
\section{Introduction}
An \emph{additive square} consists of two adjacent nonempty blocks
having the same length and the same sum. For example, $14\,23$ is
one even though its two blocks have different letter counts. Brown and
Freedman asked the corresponding question about equal consecutive sums
in a bounded sequence of positive integers \cite{BF}.
Gabri\'c and Shallit constructed an infinite additive-square-free word
on the five integers $0,1,B,B^2,B^3$, where $B=654\cdot85^{22}+1$
\cite[Theorem 1]{GS}. Their word is $2$-automatic; here we compare
alphabet diameters, without claiming the same automaticity. The ratio
of their explicit diameter to ours is $B^3/124\simeq4.95\times10^{133}$;
this is a comparison with that construction, not a lower bound.
Four integers suffice \cite{four}, and an explicit four-letter construction has diameter $9946$ \cite{fourD}.
Allowing six instead gives a different extremal problem; a
six-letter example has diameter $93$ \cite{six}.

Let $D_5$ denote the least value of $\max A-\min A$ over five-element
sets $A\subset\Z$ that occur as the \emph{entire} alphabet of an
infinite additive-square-free word. The result below supplies a bound
on $D_5$ and gives an exact answer to a different question in which one
holds the sequence of labels fixed.
\begin{theorem}\label{t:main}
There is an explicit infinite word $u$ on labels $0,\ldots,4$ such that:
\begin{enumerate}
\item The assignment $(6,0,101,116,124)$ produces an
additive-square-free word, and all five values occur. In particular
$D_5\le124$.
\item If an injective assignment $\lambda:\{0,\ldots,4\}\to\Z$
makes even the first $8192$ labels of $u$ additive-square-free, then
$\diam(\operatorname{im}\lambda)\ge124$.
\end{enumerate}
\end{theorem}
The two parts use finite computation in opposite ways. To exclude an
additive square of \emph{arbitrary} half-length, we show that it would
descend to a shorter square in a fixed source word. By contrast, a
single finite prefix suffices to prevent a relabeling of the \emph{same}
word. A longer search on that label sequence cannot improve the bound.
The construction below and the data in Appendix~\ref{s:data} specify
the word without reference to a search procedure.

\section{Descent for a prefix coordinate}
For an integer sequence $Y$ indexed by the nonnegative integers set
\begin{equation}\label{eq:delta}
\Delta_hY(n)=Y(n)-2Y(n+h)+Y(n+2h).
\end{equation}
If $P(n)=\sum_{j<n}x_j$, the source word $x$ contains an additive
square at $(n,h)$ precisely when $h>0$ and $\Delta_hP(n)=0$.

\begin{lemma}\label{l:desc}
Suppose $x$ takes values in $E=\{0,\ldots,13\}$ and
\begin{equation}\label{eq:des}
Y(qn+r)=Cn+mP(n)+F_r(x_n)\qquad(0\le r<q),
\end{equation}
where $q\ge2$, $m>0$ and $C$ is an integer. Assume the following
finite conditions.
\begin{enumerate}
\item In each column $r$, every $F_r(a)$ equals $H_r$ or $L_r+ma$.
If neither formula holds throughout that column, require
$m\nmid 2(H_r-L_r)$.
\item Set $K_r=\{F_r(a)\bmod m:a\in E\}$ and extend by
$K_{jq+r}=jC+K_r$ modulo $m$. For $0\le r<q$ and $0<d<q$,
no choice $v_j\in K_{r+jd}$ satisfies $v_0-2v_1+v_2=0\bmod m$.
\end{enumerate}
If $\Delta_hY(qn+r)=0$ for $h>0$, then $h=qv$ and
$\Delta_vP(n)=0$ or $\Delta_vP(n+1)=0$.
\end{lemma}
\begin{proof}
Write $h=qv+d$. Reduction of \eqref{eq:des} modulo $m$ cancels the
term $C(n+jv)$ at the three cuts; the remaining carries are precisely
those in $K_{r+jd}$. Thus $d=0$. The three cuts now lie in a single
column. If both formulas are present there, using different branches
would leave one of $\pm(H_r-L_r)$ or $\pm2(H_r-L_r)$ modulo $m$.
All are nonzero. A common constant branch leaves
$m\Delta_vP(n)=0$; a common affine branch leaves
$m\Delta_vP(n+1)=0$, since $P(n)+x_n=P(n+1)$.
\end{proof}

\subsection*{The source} Let $S$ be the $153$-uniform substitution on
$E$ in Appendix~\ref{s:data} and $x=S^\infty(13)$; the last image
starts in $13$. The image of $a$ has sum $702+45a$. Taking $F_r(a)$
to be the sum of its first $r$ entries gives \eqref{eq:des} for
$Y=P$, $q=153$, $C=702$ and $m=45$. In each column we take
$H_r=F_r(13)$ and $L_r=F_r(0)$. Of the $153$ columns, $68$ use
one formula throughout; the other $85$ pass the nondivisibility test.
For condition (2), loop over $(r,d)$ and the Cartesian product of the
three indicated residue sets: none of $87\,108$ choices gives zero.
These finite checks use only the substitution in the appendix.
A square of least positive half-length $h$ would therefore yield one with half-length $h/153$ by Lemma~\ref{l:desc}. This proves $x$ is additive-square-free.

\section{From equal sums to variable lengths}\label{s:rows}
Our encoding uses positive weights $W=(7,1,102,117,125)$ indexed,
in that order, by the output labels. There are two identities
\begin{equation}\label{eq:swaps}
117=7+7+1+102,\qquad 125=7+1+117 .
\end{equation}
The right-hand sides cost respectively three and two additional
letters, but leave the sum unchanged. We shall arrange these length
changes in a fixed order. Which changes actually occur in a row is
determined by one source letter and its row type as follows.

For $i=15n+b$ and $0\le y<14$ define
\begin{equation}\label{eq:phases}
Q_y(i)=162n+18P(n)+f_y(b,x_n),\qquad Q_{14}(i)=Q_0(i+1).
\end{equation}
To get $f_y(b,a)$ from the tables, choose bank $H$ if
$(b,y)\le\mathrm{cut}[a]$ lexicographically, bank $L$ otherwise.
For its $y$th index pair $(k,z)$ and its entry $M_{kb}$ set
\begin{equation}\label{eq:lookup}
f_y(b,a)=6b+z+M_{kb}+18a\,\mathbf{1}_{\text{bank }L}.
\end{equation}
No blank entry is selected. Write $V_y(i)=Q_{y+1}(i)-Q_y(i)$.
With $y$ in natural order its two possible values are $0$ and $d_y$,
where
\begin{equation}
(d_y)=(2,3,2,3,3,2,3,3,2,3,3,3,3,2).
\end{equation}
The permutation of these changes matters. Put
\begin{align}
\pi&=(0,1,2,7,6,4,5,3,8,11,10,12,13,9),\\
T_t(i)&=Q_0(i)+\sum_{j<t}V_{\pi_j}(i) \qquad(0\le t\le14).
\label{eq:T}
\end{align}
In particular $T_0=Q_0$ and $T_{14}(i)=Q_0(i+1)$.
To check the intermediate $T_t$, write $T_t(15n+b)$ as
$162n+18P(n)+\widetilde f_t(b,x_n)$ using \eqref{eq:T}.
For $Q_{14}$ the local table is $f_0(b+1,a)$ for $b<14$, and
$162+18a$ for $b=14$, as $f_0(0,a)=0$. Apply the two finite tests
of Lemma~\ref{l:desc} to each local table, with $q=15,C=162,m=18$.
All columns pass condition (1) and none of the $19\,026$ choices
in condition (2) gives zero. Since $x$ is additive-square-free, this gives
\begin{equation}\label{eq:safe}
\Delta_hT_t(i)\ne0 \qquad (i\ge0,\ h\ge1,\ 0\le t\le14).
\end{equation}

\subsection*{The output row} Read the following string of labels,
joining the three lines. Each bracket denotes one variable group; all
digits outside brackets are individual fixed groups.
\begin{verbatim}
[013]03424[1020]40302[301]32[0210]1402[0120]2421
[2010]41[013]20304[2010]414324012141213212[031]
[2010]24032[0210]42404[1020]1432[031]2141[0120]43041
\end{verbatim}
Index the brackets from $t=0$. In row $i$, retain all digits of bracket
$t$ if $V_{\pi_t}(i)\ne0$. Otherwise replace a four-digit bracket
by label $3$ and a three-digit bracket by label $4$. The equalities
\eqref{eq:swaps} show that every row has total weight $D=6923$.
There are $B=82$ groups. The length of row $i$ is
$B+Q_0(i+1)-Q_0(i)$. Concatenating the rows gives the promised
infinite label word $u$.

\section{The two exceptional cut triples}\label{s:cuts}
The all-long row gives a set $C_*$ of $119$ prefix weights, including
zero and excluding $D$. Each actual cut in the infinite word has
unique weight coordinate $Di+s$ with $s\in C_*$, since the short
groups only delete internal cuts; a cut at the end of a row belongs
to the next row. For an offset $s$, let $t_s$ count the variable
groups strictly before its group, and let $c_s$ count all groups
strictly before its group plus its depth in that group in the all-long
row. If the cut is internal, its group is necessarily long.
Telescoping the lengths of earlier rows and adding completed length
changes inside this row gives the cut's \emph{letter} coordinate
\begin{equation}\label{eq:cut}
Bi+c_s+T_{t_s}(i)-Q_0(0).
\end{equation}
This is the reason to use two coordinates: equal sums alone
leave exceptional triples, while equal lengths impose another congruence.

For each $s$ and $0\le b<15$, form the residue set $R_s(b)$ consisting
of $\widetilde f_{t_s}(b,a)\bmod18$ for $a\in E$ whose row
$(b,a)$ actually contains $s$. For three cuts with offsets $s_0,s_1,s_2$
and rows $i,j,k$, equal sums imply that
\begin{equation}\label{eq:d}
d=i-2j+k=(2s_1-s_0-s_2)/D\quad\text{is integral}.
\end{equation}
If the blocks also have equal length, \eqref{eq:cut} implies
\begin{align}
r_* &=-Bd-c_{s_0}+2c_{s_1}-c_{s_2}\pmod {18},\\
r_* &\in\bigcup_{b,e=0}^{14}
  \big(R_{s_0}(b)-2R_{s_1}(e)+R_{s_2}(2e-b+d\bmod15)\big).
\label{eq:exclude}
\end{align}
This union may treat source letters as independent; it is used only
as a superset of the actual residues.

For clarity, the entire off-diagonal test is given below. For all
$119\cdot118$ ordered pairs $s_0\ne s_1$ compute the least
residue $s_2=(2s_1-s_0)\bmod D$. Discard it unless it is in
$C_*$. Up to reversal two triples remain. The final column is the
right-hand side of \eqref{eq:exclude}, computed from the $210$ row
types and read modulo $18$.
\begin{center}\small
\begin{tabular}{@{}lrrl@{}}\toprule
$(s_0,s_1,s_2)$ & $d$ & $r_*$ & Residue superset\\\midrule
$(4443,4553,4663)$ & $0$ & $1$ & $0,2,3,5,6,8,9,11,12,14,15,17$\\
$(5123,1779,5358)$ & $-1$ & $17$ & $0,1,3,4,6,7,9,10,12,13,15,16$\\\bottomrule
\end{tabular}
\end{center}
In both cases the required residue is absent. Reversal leaves the
test unchanged. If $s_0=s_1$ then congruence forces $s_2=s_1$
as well. Thus any additive square would have a single common offset.
Its three weight coordinates are then in strict arithmetic progression
because all weights are positive and both blocks are nonempty.
The three row indices are consequently $i,i+h,i+2h$ with $h>0$.
Taking the second difference of their letter coordinates in
\eqref{eq:cut} gives $\Delta_hT_{t_s}(i)=0$, contrary to
\eqref{eq:safe}. Finally subtract one from each weight. Equal-length
blocks change their sums by the same amount, and each of the five labels
occurs among the fixed groups of every row. This proves
Theorem~\ref{t:main}(1).

\section{An obstruction to reducing the diameter by relabeling}
Let $N=8192$, and denote the number of occurrences of label $j$ in
$u_0\cdots u_{t-1}$ by $A_j(t)$. The finite prefix is obtained by
iterating $S$ from $13$ until sufficiently many rows have been generated
by Section~\ref{s:rows}, and stopping at the $N$th label. For each
$i\ge0,h\ge1,i+2h\le N$ take the balanced vector
\begin{equation}\label{eq:parikh}
 v(i,h)=\bigl(A_j(i)-2A_j(i+h)+A_j(i+2h)\bigr)_{0\le j<5}.
\end{equation}
An assignment $w\in\Z^5$ makes these two blocks equal in sum if and
only if $v(i,h)\cdot w=0$. No vector $v(i,h)$ is zero, by
Theorem~\ref{t:main}(1); thus we may divide by the greatest common divisor of the
coordinates and make the first nonzero coordinate positive.
This leaves its forbidden hyperplane unchanged. Enumerating the
$\lfloor N^2/4\rfloor=16\,777\,216$ block pairs in \eqref{eq:parikh}
gives $123\,489$ distinct primitive hyperplanes.

\begin{proposition}\label{p:cover}
Every injective $w\in\Z^5$ of diameter at most $123$ lies on one of
these $123\,489$ hyperplanes.
\end{proposition}
\begin{proof}[Proof by finite enumeration]
Set $D'=123$. Subtract $w_4$ and, if necessary, change all signs.
Because the vectors are balanced and $w_0\ne w_4$, it suffices to
check $w=(a,b,c,e,0)$ with $a>0$. Enumerate $a=1,\ldots,D'$.
Extend $(0,a)$ first by $b$ and then by $c$: for a current tuple
with minimum $l$ and maximum $r$, the possible next entries are
precisely the unused integers in $[r-D',l+D']$. Apply the same rule
to obtain the candidate set for $e$. For each primitive vector
write $p=v_0a+v_1b+v_2c$. If $v_3=0=p$, delete every candidate
for $e$; if $v_3\ne0$ and $v_3$ divides $-p$, delete $-p/v_3$.
Ignore deletions outside the candidate set and stop checking a
triple as soon as its set is empty. All $3\,631\,452$ triples have
empty candidate sets.

An independent enumeration normalizes only by translation: the
unique minimum is zero and its label is chosen in five ways.
Assign distinct values from $1$ through $123$ to three of the other
labels, and remove all forbidden values of the fourth by the same
linear test. Reconstructing the normals directly from the label
prefix, this checks $5\cdot123\cdot122\cdot121=9\,078\,630$ triples
without a reflection symmetry. No assignment survives.
The appendix and these rules specify both finite computations.
\end{proof}
Part (2) of Theorem~\ref{t:main} follows from
Proposition~\ref{p:cover}. The diameter $124$ is attained by the
assignment in part (1). The obstruction applies to the given label order (and to any word
containing its obstructing factor), not to arbitrary five-letter words.
In particular, it leaves open whether $D_5<124$.

\subsection*{Computational material}
The supplementary file \texttt{clock.json} transcribes the numerical
data printed below. The certificate checks the finite hypotheses in
Sections 2--4 and the obstruction in Section 5. The reduction in Sections 2--4, not an extrapolation from a long output
prefix, gives avoidance for all starting positions and positive lengths.
\subsection*{Provenance and AI use}
The source substitution, initial phase tables, and descent criterion
come from earlier work by the two authors on a six-letter
construction. The numerical data are reused under CC BY 4.0. We
reproduce them to specify the construction independently. The phase
order, variable-length output coding and cut tests specify the
five-letter example of this paper. OpenAI ChatGPT assisted with
construction searches, the preparation of verification code, and
drafting and revising the exposition. The manuscript and numerical
tables are distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.

\appendix
\section{Substitution and phase data}\label{s:data}
The source image $S(a)$ is written in base-$16$ digits as a string
of labels, not as an integer; the row labels are also hexadecimal. Concatenate the three successive
groups of $51$ digits in each entry. Bank entries marked by a dot are
unused. All tuple coordinates, row numbers and column numbers start
at zero. These data and the bracket string in Section~\ref{s:rows}
are the entire input to the construction.
\par\smallskip\noindent\begin{minipage}{.97\linewidth}\textbf{Source images 0--6.}
\par\begin{footnotesize}\begin{verbatim}
 0  324340410313210703243404103b37107032434041ad6371070
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 1  dc9d95410313210703243404103b37107032434041ad6371070
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 2  dc9d9a9ba3b8210703243404103b37107032434041ad6371070
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 3  dc9d9a9ba3bdcbac53243404103b37107032434041ad6371070
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 4  dc9d9a9ba3bdcbaca8c9d954103b37107032434041ad6371070
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 5  dc9d9a9ba3bdcbaca8c9d9a96031dc6ac532434041ad6371070
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 6  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9541ad6371070
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
\end{verbatim}\end{footnotesize}\end{minipage}\par
\par\smallskip\noindent\begin{minipage}{.97\linewidth}\textbf{Source images 7--13.}
\par\begin{footnotesize}\begin{verbatim}
 7  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6570
    324340410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 8  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca
    8c9840410313210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 9  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca
    8c9d9a9b5813210703243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 a  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca
    8c9d9a9b5d6876ac53243404103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 b  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca
    8c9d9a9b5d6876aca8c9d954103b8210703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 c  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca
    8c9d9a9b5d6876aca8c9d9a9b5dbd710703243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
 d  dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca
    8c9d9a9b5d6876aca8c9d9a9b5dbdc6acad243459b5dbdc6aca
    8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070
\end{verbatim}\end{footnotesize}\end{minipage}\par
\par\smallskip\noindent\begin{minipage}{.97\linewidth}\textbf{Phase data.} Entries of the cut table are in source-label order. Each bank has four rows; its index list contains the fourteen pairs $(k,z)$ in phase order.
\begin{footnotesize}\begin{verbatim}
cut   (1,2) (2,2) (3,2) (3,8) (5,2) (6,2) (6,8)
      (8,2) (9,2) (9,8) (11,2) (12,2) (13,2) (13,8)
H rows
  0  21  45  66  84 108 129 153 180 201 219 243 264 288   .
  0  21  45  66  84 108 129 156 180 201 219 243 264 288   .
  0  21  45  63  84 108 129 156 180 198 219 243 264   .   .
  0  24  45  63  87 108 132 159 180 198 222 243 267   .   .
H idx (0,0) (0,0) (1,0) (1,2) (1,5) (1,8) (1,10)
      (1,13) (1,16) (1,16) (1,19) (2,22) (2,25) (3,25)
L rows
  .   .   0   3   9  12  12  18  27  30  36  39  39  45  48
  .   0   6   9  15  15  18  24  33  36  42  42  45  51  54
  .   0   6   9  15  15  18  27  33  36  42  42  45  51  54
  .   0   3   9  12  12  18  27  30  36  39  39  45  48  54
L idx (0,20) (0,22) (1,19) (1,21) (1,21) (2,21) (2,21)
      (2,21) (2,21) (2,21) (3,24) (3,24) (3,24) (3,24)
\end{verbatim}\end{footnotesize}
\end{minipage}\par\smallskip\noindent The SHA-256 of the $8192$ labels as ASCII digits with no newline is\par\noindent{\footnotesize\ttfamily ffe5152c73c70939f6375489cdac9bc5c9ecfb51ba2054d850f19c8c59056a18}.

\end{document}